\documentclass[12pt,a4paper]{article}
\usepackage[margin=23mm,top=23mm,bottom=22mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{HTML}{143C53}
\definecolor{accent}{HTML}{006955}
\usepackage[colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent,pdfauthor={Daniel Kanaan}]{hyperref}
\newtheoremstyle{focus}{6pt}{6pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{focus}\newtheorem{thm}{Theorem}\newtheorem{prop}[thm]{Proposition}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\head}[1]{\par{\color{ink}\Large\bfseries #1\par}\vspace{3pt}}
\newcommand{\sub}[1]{\par\textbf{\color{ink}#1.}\enspace}
\newcommand{\byline}{\smallskip\textbf{Daniel Kanaan}\enspace\href{https://orcid.org/0009-0006-5641-1345}{\small ORCID 0009-0006-5641-1345}\hfill 2 January 2027\par\medskip}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\nominal}{\begin{pmatrix}
18901&22911&22561&39037\\
29242&29450&26206&29347\\
21974&26009&21744&36876\\
32308&28011&32313&25181\\
38854&34538&35400&19039\\
39466&34749&36246&18395
\end{pmatrix}}
\newcommand{\disclosure}{Daniel Kanaan chose the problem, directed the research, required one common range table for all poses in each example and requested counterexamples, literature checks and formal verification. He checked and understood why reflection gives two distinct poses per form, without claiming to have understood or verified all the proofs. Under his direction, OpenAI's ChatGPT developed the mathematical arguments, searched the literature, performed the computations and checks, wrote the Lean code and drafted the manuscript. Independent expert review is pending.}
\newcommand{\running}{RIGIDITY OF \(K_{4,6}\) \quad / \quad LEAN CERTIFICATES}
\hypersetup{pdftitle={Thirty-six Euclidean realizations of one labelled 4-by-6 range table}}
\begin{document}
{\color{ink}\huge\bfseries Thirty-six Euclidean realizations\\of one labelled \(4\times6\) range table\par}
\byline
\textbf{Abstract.} How many different spatial configurations can give exactly the same ranges from four senders to six receivers? We give an explicit rational table admitting at least 36 injective, infinitesimally rigid realizations up to Euclidean isometry. Counting the two orientations separately gives at least 72 poses. All 24 lengths can vary independently in a stated box. We also give a second certificate for a different table of squared ranges. Lean 4 verifies the existence, regularity and distinction of these configurations over the real numbers. Neither proof requires an upper bound on the number of complex solutions.

\head{1\quad The common ranges}
The graph is the labelled complete bipartite graph \(K_{4,6}\). Its anchors are \(0,\ldots,3\) and its receivers \(4,\ldots,9\). Only cross-part distances are specified. A \emph{form} identifies all Euclidean isometries. A \emph{pose} identifies translations and proper rotations. A placement is \emph{regular} here if every first-order velocity preserving the bars is a rigid motion.

\begin{thm}[Rational ranges]\label{main}
Let \(\ell\) have rows indexed by receivers and columns by anchors in the above order, with
\[
  \ell=10^{-4}\nominal .
\]
For every real table \(L\) with \(|L_{ij}-\ell_{ij}|\le 2^{-101}\) independently at all entries, the lengths are positive and any length is less than \(2.146\) times any other. The same \(L\) admits at least \(36\) regular injective forms with affinely independent anchors. They give \(72\) pairwise distinct regular poses, grouped in mirror pairs.
\end{thm}

For instance, the measured bar from receiver 4 to anchor 3 has length \(3.9037\) in the central example. It has that length in every pose. The small box above gives a rigorous sufficient tolerance. It gives no estimate of the largest feasible perturbation.

\sub{Point of comparison}Martyushev \cite[Sec.~4.1]{M} reports up to 20 well-separated real reconstructions in numerical tests of this same calibration problem. The comparison is with 36, identifying mirrors. Our distances were selected for high multiplicity. We make no inference about the frequency of such data or the speed of a solver.
\newpage
\head{2\quad Geometry and a second example}
Write \(d_{ij}=L_{ij}^2\). Translate anchor 0 to the origin and use the other anchors as columns of \(A\). Let \(X_i\) be the column of coordinates of receiver \(i\). Row \(i-4\) in the Lean data denotes vertex \(i\). Define
\[
 H=A^TA,\quad h_i=d_{i0},\quad b_{ij}=(h_i-d_{ij})/2\quad(1\le j\le 3).
\]
Subtracting two sphere equations gives \(A^TX_i=b_i+\frac12\diag H\). This removes eighteen receiver coordinates and leaves six entries of a symmetric matrix when the anchors are independent.

\begin{prop}[A free bar]\label{fixed}
Even if the bar \(4\)--\(3\) is omitted, every real placement with the remaining 23 nominal distances in Theorem~\ref{main} has affinely independent anchors and affinely independent receivers \(5,6,7,8\).
\end{prop}
\begin{proof}
Put \(M_{ij}=d_{ij}-d_{i0}-(d_{5j}-d_{50})\) for \(i=6,7,8\) and \(j=1,2,3\). If the rows of \(U\) are \((X_i-X_5)^T\), then \(M=-2UA\). The exact determinant is
\[
   \det M=-676938235320844103832244\,/\,10^{24}.
\]
Since \(M\) has rank three, so do both factors. No equation for receiver 4 enters this argument. For the classical singularity criterion see \cite[Prop.~4.7]{W}.
\end{proof}

\sub{A second table}The following entries specify \emph{squared} ranges, unlike the first table. Read each line from left to right, then divide by \(2^{69}\).
{\small\[
\setlength{\arraycolsep}{2.4pt}
\begin{array}{@{}rrrr@{}}
14768665228585387911&378134606370045841216&958113374197803555712&15938951559453070729\\
20648882093046508502&378385271608713038528&955372725627373991168&20442418712707637998\\
48224469136573647516&407980920140697530848&985646686478879256320&49462030734806517616\\
26423587231618406396&390207238938402858240&970150223674134847616&28315407166051985304\\
62407126291151072724&407223416603869326304&977184099514932517312&59431737552609868192\\
20483839299991021856&385924628586818973024&966821257644915556480&22604243823926504550
\end{array}
\]}
\begin{thm}[Dyadic squares]\label{two}
Let \(d^*\) be this second table. For every real array \(d\) with \(|d_{ij}-d^*_{ij}|\le 2^{-231}\) all entries are positive and the squared ranges \(d\) admit at least \(36\) regular injective forms with affinely independent anchors, giving \(72\) distinct regular poses in mirror pairs.
\end{thm}

Why keep two examples? Their remaining algebraic solutions behave differently, as studied in the companion manuscript \emph{A sharp regular count along a one-bar family for the spatial graph \(K_{4,6}\)}. Neither the classification of those other solutions nor their count enters either theorem here.

In the calibration problem with known propagation speed and synchronized clocks, Kuang et al.\ \cite[Sec.~3, Fig.~1]{K} already distinguish real algebraic solutions from physically valid ones. Here we certify positive definiteness for every reported form.
\newpage
\head{3\quad Isolating positive Gram matrices}
We give a common proof for the two tables. In each of six equations write \(q_i=\diag H+2b_i\), \(D=\det H\) and \(C=\adj H\). The polynomial map to be solved is
\[
 F_i(H,d)=q_i^TCq_i-4h_iD.
\]
We work throughout in the ordered coordinates \(11,12,13,22,23,33\) and the maximum norm. On \(H>0\), \(F_i=0\) says precisely that the receiver \(X_i=A^{-T}q_i/2\) has squared norm \(h_i\). Subtracting the three sphere equations as on page 2 then recovers the other squared ranges. For related approaches to certification see the interval tests of \cite{BRT} and the formalized radii polynomial method of \cite{WMG}. Here the checks are direct inequalities on rational data.

\sub{Certificate}For each example the data consist of 36 rational symmetric centers \(c\) and 36 rational preconditioners \(E\). In the source the stored matrix \(W\) represents \(E/D(c)\). Write \(J=\partial_H F\) and denote the central squared data by \(d_0\). The following bounds hold at each center, with \(m\) the exponent in the minimum leading-minor bound and \(P\) an operator norm bound.
\[
\begin{array}{lrrrrr}
\toprule
  &m & \|F(c,d_0)\|_\infty\le & P & R & \varepsilon\\
\midrule
\text{Rational ranges} &20&2^{-148}&6\cdot 2^{14}&2^{-49}&2^{-98}\\
\text{Dyadic squares} &60&2^{-208}&6\cdot 2^{80}&2^{-116}&2^{-231}\\
\bottomrule
\end{array}
\]
Each \(\|c\|_\infty<63\), and its three initial principal minors exceed \(2^{-m}\). Each \(\|E\|_\infty\le P\) and \(\|I-EJ(c,d_0)\|_\infty\le 6\cdot2^{-30}\). These are row-sum bounds. They follow by clearing denominators and checking integer inequalities for each stored tuple. In each table, the first coordinates of the centers differ pairwise by more than \(2R\). This last test distinguishes the unmeasured squared distance from anchor 0 to anchor 1.

\sub{Uniform estimates}Allow \(\|H-c\|_\infty\le R\) and \(\|d-d_0\|_\infty\le\varepsilon\). Every input has absolute value below 64. Each initial minor varies by at most \(6\cdot6\cdot3\cdot64^2 R<2^{-m}\). Thus the boxes are positive definite. The absolute coefficient sum of each homogeneous quartic is at most \(9\cdot 3^2\cdot2+4\cdot6=186\) before cancellation. First and second partial derivatives are bounded respectively by
\[
  186\cdot4\cdot64^3<2^{28},\qquad 186\cdot4\cdot3\cdot64^2<2^{24}.
\]
Only four data entries occur in a row of \(F\). A Jacobian entry varies in at most ten arguments. Hence, with \(f\) the tabulated residual bound,
\[
 \|EF(c,d)\|_\infty\le P(f+4\cdot2^{28}\varepsilon)\le R/4,\qquad
 \|I-EJ(H,d)\|_\infty\le 6\cdot2^{-30}+60P\,2^{24} R\le 1/4 .
\]
Both tests use the same perturbed data for all 36 centers.
\newpage
\head{4\quad Recovering the poses}
The map \(H\mapsto H-EF(H,d)\) sends each closed box strictly into itself and contracts there. Completeness gives a fixed point \(H_*\). Since \(\|I-EJ(H_*,d)\|_\infty<1\), the square product \(EJ(H_*,d)\) is invertible. Thus \(E\) and \(J(H_*,d)\) are invertible, and \(F(H_*,d)=0\). This yields a simple root in each of 36 disjoint positive boxes.

\sub{Reconstruction}Choose an upper triangular \(A\) with positive diagonal satisfying \(H_*=A^TA\). Its columns and the origin give four affinely independent anchors. Form \(X_i\) as in Section 3. All ranges are positive. The six entries of the first column of squared ranges remain distinct. Indeed, the first table has distinct numerators with denominator \(10^8\) after squaring, and the second has distinct numerators with denominator \(2^{69}\). Twice the corresponding data tolerance is smaller than the respective grid step. Thus two receivers cannot coincide, and the ten labelled vertices are distinct.

\sub{Infinitesimal rigidity}Differentiate the measurement equations at a placement, along an arbitrary velocity annihilating the differentials of all 24 squared ranges. Remove the translational velocity of anchor 0. The polynomial identities \(F(H,d)=0\), valid on all nearby placements with independent anchors, imply \(J(H_*,d)\dot H=0\). Hence
\[
  \dot A^TA+A^T\dot A=0,\qquad \Omega=\dot A A^{-1},\qquad \Omega^T=-\Omega .
\]
Differentiating \(A^TX_i=q_i/2\) now gives \(\dot X_i=\Omega X_i\). Together with the translation this is a rigid motion. The formal proof works directly with the corresponding linear identities for velocities.

\sub{Mirrors}Distinct first Gram entries give distinct squared anchor distances, preserved by all isometries. Reflect every placement by \((u,v,w)\mapsto(u,v,-w)\). This preserves the bar equations and rigidity and reverses the nonzero oriented determinant of its three anchor columns. Proper motions preserve this determinant. Therefore the reflected poses are distinct from the original poses, and the 36 pairs are mutually disjoint.

\sub{Lengths versus squares}For the first table, if \(|L_{ij}-\ell_{ij}|\le 2^{-101}\), then
\[
1.8394\le L_{ij}\le 3.9467,\qquad
 |L_{ij}^2-\ell_{ij}^2|=|L_{ij}-\ell_{ij}|\,|L_{ij}+\ell_{ij}|\le 2^{-98}.
\]
As \(3.9467<2.146\cdot1.8394\), this proves the ratio bound. The second theorem already uses squared ranges. This completes the proofs of Theorems~\ref{main} and~\ref{two}.\hfill\(\square\)

\sub{What remains open}The generic complex count of 38 classes modulo complex Euclidean isometries \cite{K,G,M} leaves open whether 38 regular Euclidean forms can coexist. An obstruction to attaining 38 would have to survive a change of all 24 ranges. A sharp bound on one line of range data cannot decide this question.
\newpage
\head{5\quad Formal scope and reproducibility}
The \href{https://github.com/cedredany-cyber/k46-regular-poses/tree/7f62152062ab0baf7ae3ada98ce76adb43500752}{archived proof files} in \texttt{Lean/} use Lean 4.19.0 and the matching Mathlib release. Each data set has its own import tree. The names of common lemmas are shared, so the two trees must be built in separate output directories. The integer centers and matrix entries are part of the proof sources. The checker needs no numerical solver or external certificate oracle.

\begin{center}
\small\begin{tabular}{@{}lll@{}}
\toprule
Project & Declaration under \texttt{G76.Concrete} & Conclusion\\
\midrule
\texttt{N72} & \texttt{robustPoses}, \texttt{exactPoses} & Theorem 1\\
\texttt{N72} & \texttt{span23} & Proposition 2\\
\texttt{Franchi36} & \texttt{secondBox}, \texttt{secondExact} & Theorem 3\\
\bottomrule
\end{tabular}
\end{center}
In \texttt{Space267.lean}, \texttt{rigid} quantifies over all infinitesimal velocities of the ten vertices. The relation \texttt{directlyCongruent} uses a translation and three orthonormal columns of determinant one. In \texttt{Mirrors.lean}, \texttt{paired} supplies 36 representatives and their explicit reflections. Equality of the full distance arrays of two representatives forces equal indices. The formal statements are thus about placements of the graph itself.

\sub{Verification boundary}The archived scripts build 31 proof modules per project and check the final declarations. The real conclusions use only propositional extensionality, classical choice and quotient soundness. The integer tests use kernel reduction. Mathlib dependencies are precompiled. The paper's proofs do not use the additional Python computations in the companion paper. In particular these Lean theorems assert lower bounds. They make no assertion of exhaustiveness, maximality, priority or resolution of Problem~6 of \cite{GKT}.

\sub{Authorship and AI}\disclosure

\end{document}